\documentclass[12pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage{tikz}
\tikzset{finite graph/.style={every node/.style={draw=none,fill=white,
inner sep=1.5pt,font=\small}}}
\usepackage{listings}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,unicode]{hyperref}
\usepackage[switch,mathlines]{lineno}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem} 
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\DeclareMathOperator{\rank}{rank}
\newif\ifshowlineno
\showlinenofalse
\allowdisplaybreaks[2]
\title[Finiteness of five-body Dziobek configurations]{Finiteness of Dziobek central configurations in the Newtonian five-body problem}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{December 19, 2026}
\hypersetup{pdfauthor={Kefeng Liu and Yangshanshan Liu}}

\begin{document}

\begin{abstract}
For any five positive masses, we prove that Newtonian central configurations of affine dimension three form finitely many similarity classes. After normalization, the Gale coordinates uniquely determine the mutual distances between the five bodies. We prove that every real solution of the reduced polynomial system with nonzero Gale vector and positive distances is isolated in the complex zero set. If a positive-dimensional component contained such a solution, we could cut out an algebraic curve through that point. On the associated compact connected Riemann surface, the coordinates become meromorphic functions and the potential is constant. Its value at the real solution gives a strict bound. Using this bound, we show that the common value of the row sums in the reduced system is holomorphic everywhere and has an isolated zero. This contradicts the constancy of holomorphic functions on a compact connected Riemann surface.
\end{abstract}
\maketitle

\ifshowlineno\linenumbers\fi

\section[Introduction and Gale reduction] {Introduction \texorpdfstring{and Gale reduction}{and Gale reduction}}
\label{sec:introduction}

Consider $n$ bodies of fixed masses $m_i>0$ at distinct positions $x_i\in\R^d$. Write $x=(x_1,\ldots,x_n)$, $r_{ij}=|x_i-x_j|$, $m_0=\sum_{i=1}^n m_i$, and $c=m_0^{-1}\sum_{i=1}^n m_ix_i$ for the center of mass. With the gravitational constant set to one, the Newtonian equations are
\[
 m_i\ddot x_i=\sum_{j\ne i}m_i m_j\frac{x_j-x_i}{r_{ij}^3}
 =\frac{\partial\mathcal U}{\partial x_i},
 \qquad 1\le i\le n.
\]
The positive Newtonian potential function and the moment of inertia about the center of mass are, respectively,
\[
 \mathcal U(x)=\sum_{i<j}\frac{m_i m_j}{r_{ij}},\qquad
 \mathcal I(x)=\sum_{i=1}^n m_i|x_i-c|^2
 =\frac{1}{m_0}\sum_{i<j}m_i m_jr_{ij}^2.
\]
Following Moeckel~\cite{Moe15}, we call a collision-free configuration \emph{central} if there is a single $\lambda>0$ such that
\[
 \sum_{j\ne i}m_j\frac{x_i-x_j}{r_{ij}^3}
 =\lambda(x_i-c),\qquad 1\le i\le n.
\]
In particular, a body at the center of mass has zero acceleration. Since $\nabla_{x_i}\mathcal U=-\sum_{j\ne i}m_i m_j(x_i-x_j)/r_{ij}^3$ and $\nabla_{x_i}\mathcal I=2m_i(x_i-c)$, the central configuration equations are equivalent to
\[
 \nabla_x\mathcal U+\frac{\lambda}{2}\nabla_x\mathcal I=0.
\]
Here $\nabla_x$ differentiates with respect to all positions. The scaling laws $\mathcal U(tx)=t^{-1}\mathcal U(x)$ and $\mathcal I(tx)=t^2\mathcal I(x)$, differentiated at $t=1$, give
\begin{equation}\label{eq:cc-energy}
 \mathcal U=\lambda\mathcal I,\qquad
 \frac{\lambda}{m_0}=1\ \Longrightarrow\ \mathcal U=m_0\mathcal I.
\end{equation}
These configurations generate homothetic motions, in which the shape is preserved while its size changes~\cite{Moe15}. Throughout this paper, configurations are considered up to translations, orthogonal transformations (including reflections), and positive dilations, with the body indices fixed.

In modern terms, the \emph{Chazy--Wintner--Smale conjecture} asserts that, for every $n\ge2$ and every choice of positive masses $m_1,\ldots,m_n$, there are only finitely many similarity classes of Newtonian central configurations~\cite{Cha18,Win41}. In 1998, Smale~\cite{Sma98} included the planar case of this conjecture, formulated in terms of relative equilibria, as the sixth of his eighteen mathematical problems for the twenty-first century.

In the plane, Hampton and Moeckel proved finiteness for four positive masses \cite{HM06}. For the planar five-body problem, Albouy and Kaloshin proved finiteness outside a closed algebraic subset of codimension two in mass space \cite{AK12}. Recent work on the planar five-body problem for arbitrary positive masses includes preprints by Tomar \cite{Tom26}, Chen and Tong \cite{CT26}, and the present authors \cite{LL26}. The spatial proof given here is independent of these planar results.

A configuration of $n$ bodies is a \emph{Dziobek configuration} if its affine span has dimension $n-2$ \cite{Moe15}. Dziobek studied the planar four-body case \cite{Dzi00}. For five bodies this dimension is three. By projecting to mass space, Moeckel proved finiteness of Dziobek central configurations outside a proper algebraic subset of the mass ratios \cite{Moe01}. Dias studies generic finiteness for a wider class of homogeneous potentials \cite{Dia26}.

For five equal masses, Lee and Santoprete studied isolated solutions \cite{LS09}. Moczurad and Zgliczy\'nski classified the nonplanar central configurations in $\R^3$ for five and six equal masses, allowing reflections and relabeling \cite{MZ20}.

For the spatial five-body problem, Hampton and Jensen gave explicit polynomial conditions describing the exceptional masses left open by their proof \cite{HJ11}. One such condition is $m_1m_2=m_3(m_4+m_5)$. Moczurad and Zgliczy\'nski proved finiteness and gave upper bounds for the two mass vectors $(2,1,1,1,1)$ and $(2,2,2,1,1)$ on this locus \cite{MZ26}. The following theorem removes the restrictions on the masses in affine dimension three.

\begin{theorem}[Main theorem]
\label{js:theorem}
For every choice of five positive masses, the Newtonian central configurations of exact affine dimension three form finitely many similarity classes.
\end{theorem}

Proposition~\ref{js:reduced-finiteness} gives a stronger result for the reduced equations \eqref{js:angular}. For five bodies, every real solution with nonzero Gale vector $\delta$ and positive distances is isolated in the complex zero set. As in our work on the planar problem, we study complex components through real solutions. Here the affine dependence is unique up to scale. This allows us to work with the common value $\mu$ of the reduced row sums.

Suppose that a positive-dimensional component of the complex zero set passes through such a solution. We cut out an algebraic curve through it and pass to the associated compact connected Riemann surface. We show that $\mu$ is holomorphic everywhere and vanishes at every pole of the Gale coordinates. This alone would allow $\mu\equiv0$. A comparison of the rows gives a nonzero leading coefficient at each such pole. At least one Gale coordinate is nonconstant and must have a pole. Thus $\mu$ has an isolated zero, which is impossible for a holomorphic function on a compact connected Riemann surface.

The two distance sums in \eqref{js:constant-sums} coincide by the reduced equations alone. This recovers the normalized energy identity \eqref{eq:cc-energy} used in \cite{HJ11}. Differentiating the potential shows that the common value $U_0$ is constant along the curve. Positive distances and $\delta\ne0$ at the real point give $U_0>\sum_{i<j}m_i m_j$.

Two features of the five-body case are crucial. At a point where the Gale coordinates are finite, the strict bound excludes a connected graph of distance poles. A disconnected graph without isolated vertices must split into components of sizes three and two. The component on three vertices is a path or a triangle. In both cases we compare the leading terms of the rows with the strict bound. If one mass in the triangle exceeds half its total mass, we also use the vanishing of a higher Laurent coefficient of the potential. Appendix~\ref{js:hj-comparison} illustrates the argument for one of the exceptional mass relations in \cite{HJ11}. At a pole of the Gale coordinates, if four coordinates have maximal pole order, there is only one index outside this group. Comparing rows then allows us to rule out cancellation of the leading term of $\mu$.

\subsection[Gale reduction]{\texorpdfstring{Gale reduction}{Gale reduction}}
\label{js:setup}

Fix $n\ge3$ and positive masses $m_1,\ldots,m_n$. For a Dziobek configuration, choose orthonormal coordinates on its affine span and form the augmented configuration matrix
\[
 \widehat X=
 \begin{pmatrix}
  1&\cdots&1\\
  x_1&\cdots&x_n
 \end{pmatrix}\in\R^{(n-1)\times n},\qquad \rank\widehat X=n-1.
\]
Its kernel is one-dimensional. Choose a nonzero vector $\Delta=(\Delta_1,\ldots,\Delta_n)^T$ in that kernel. For instance, $\Delta_k=(-1)^{k+1}\det\widehat X_k$, where $\widehat X_k$ is obtained by deleting the $k$th column. The equation $\widehat X\Delta=0$ gives
\[
 \sum_i\Delta_i=0,\qquad \sum_i\Delta_i x_i=0.
\]
A \emph{Gale transform} is the list of rows of a matrix whose columns form a basis of $\ker\widehat X$. Here it consists of the scalars $\Delta_i$, determined up to a common nonzero factor.

Assume now that the Dziobek configuration is central. Under a dilation $x_i\mapsto tx_i$ with $t>0$, the multiplier $\lambda$ becomes $t^{-3}\lambda$, so taking $t=(\lambda/m_0)^{1/3}$ gives $\lambda/m_0=1$ for the rescaled configuration.

By \cite{Moe15}, there is a real $\kappa\ne0$ such that
\[
 m_i m_j(r_{ij}^{-3}-1)=\kappa\Delta_i\Delta_j\qquad(i\ne j).
\]
The affine dependence identities give
\[
 \sum_{i<j}\Delta_i\Delta_j r_{ij}^2
 =-\left|\sum_i\Delta_i x_i\right|^2=0.
\]
If $\kappa>0$, apply $u(1+u)^{-2/3}\le u$ for $u>-1$, with strict inequality for $u\ne0$, to $u=\kappa\Delta_i\Delta_j/(m_i m_j)$. Multiply each inequality by the positive factor $m_i m_j/\kappa$. At least two entries of $\Delta$ are nonzero, so at least one pair gives strict inequality. Summing and using $\sum_i\Delta_i=0$ yields
\[
 0=\sum_{i<j}\Delta_i\Delta_j r_{ij}^2
 =\sum_{i<j}\Delta_i\Delta_j
 \left(1+\frac{\kappa\Delta_i\Delta_j}{m_i m_j}\right)^{-\frac{2}{3}}
 <\sum_{i<j}\Delta_i\Delta_j=-\frac{1}{2}\sum_i\Delta_i^2<0.
\]
This contradiction gives $\kappa<0$. Define $\delta_i=\sqrt{-\kappa}\Delta_i/m_i$. The entries $m_i\delta_i=\sqrt{-\kappa}\Delta_i$ form a Gale transform of the central configuration. We call the mass-normalized entries $\delta_i$ the \emph{Gale coordinates}. The vector $\delta=(\delta_1,\ldots,\delta_n)$ is nonzero and satisfies
\[
 \sum_i m_i \delta_i=0,\qquad
 \sum_i m_i \delta_ix_i=0,\qquad
 r_{ij}^{-3}=1-\delta_i \delta_j>0.
\]
Replacing $\Delta$ by $a\Delta$, with $a\in\mathbb R\setminus\{0\}$, replaces $\kappa$ by $\kappa/a^2$ and $\delta$ by $\operatorname{sgn}(a)\delta$. Thus $\delta$ is unique up to its overall sign.

Use $r_{ji}=r_{ij}$ and $r_{ii}=0$. The same symmetry convention applies to all pair coefficients introduced below. The affine identities give
\[
 \sum_jr_{ij}^2m_j\delta_j=\sum_j|x_j|^2m_j\delta_j,
\]
independently of $i$. This is the normalized form of Moeckel's identity~\cite{Moe15}. Write $\mu$ for the common value of these row sums. Hence every normalized Dziobek central configuration supplies a real solution with $\delta\ne0$ and $r_{ij}>0$ of the system
\begin{equation}\label{js:angular}
 \left\{
 \begin{aligned}
 r_{ij}^3(1-\delta_i\delta_j)&=1
   \quad (1\le i<j\le n),\\
 \sum_i m_i\delta_i&=0,\\
 \sum_{j\ne i}m_j\delta_j r_{ij}^2&=\mu
   \quad (1\le i\le n).
 \end{aligned}
 \right.
\end{equation}
We call the last $n$ equations of \eqref{js:angular} the row equations. We refer to the equation indexed by $i$ as row $i$. The normalization fixes the mechanical multiplier $\lambda=m_0$, while $\mu$ remains an unknown in the row equations. Write $r=(r_{ij})_{i<j}$. The reduced solution set is
\[
 \mathcal S_n=\bigl\{(\delta,r,\mu)\in
 (\R^n\setminus\{0\})\times\R_{>0}^{\binom{n}{2}}\times\R:
 \text{\eqref{js:angular} holds}\bigr\}.
\]
On the positive real branch, $\delta$ determines each $r_{ij}$, and any row then determines $\mu$.
\begingroup
\begin{proposition}[Complex isolation of the positive-distance real solutions]
\label{js:reduced-finiteness}
For any fixed $m_1,\ldots,m_5>0$, every real solution of \eqref{js:angular} with $\delta\ne0$ and $r_{ij}>0$ for all $i<j$ is isolated in the complex zero set of \eqref{js:angular}. In particular, $\mathcal S_5$ is finite.
\end{proposition}
\endgroup
We prove the proposition in Subsection~\ref{js:compact-contradiction}.

For the geometric consequence, let $\mathcal D$ denote the set of distance vectors $(r_{ij})_{1\le i<j\le5}$ of five-body Dziobek central configurations normalized by $\lambda/m_0=1$. The reduction above gives
\[
 \mathcal D\subseteq
 \bigl\{(r_{ij})_{i<j}:(\delta,r,\mu)\in\mathcal S_5\bigr\}.
\]
The distances determine the Gram matrix of the vectors $x_i-x_5$, since their pairwise inner products satisfy
\[
 \langle x_i-x_5,x_j-x_5\rangle
 =\frac{r_{i5}^2+r_{j5}^2-r_{ij}^2}{2},\qquad 1\le i,j\le4,
\]
where $r_{ii}=0$. Two realizations with the same Gram matrix give the same squared norm to every corresponding linear combination. Matching the relative position vectors therefore defines an isometry between their spans, which extends to an orthogonal transformation. Restoring the translation shows that the distances determine the normalized configuration up to isometry. Hence finiteness of $\mathcal S_5$ implies finiteness of similarity classes of five-body Dziobek central configurations.

\section[A complex curve through a real solution]{\texorpdfstring{A complex curve through a real solution}{A complex curve through a real solution}}
\label{js:section}

Fix $n\ge3$ and $m_1,\ldots,m_n>0$. Let $V_n\subset\mathbb C^{n+\binom{n}{2}+1}$ be the zero set of \eqref{js:angular} in the coordinates $(\delta,r,\mu)$, with no inequalities imposed. It has finitely many irreducible components \cite[Chap.~I, \S1, Prop.~1.5 and Cor.~1.6]{Har77}. Each zero-dimensional component is a single point, since points are closed and irreducible. By maximality, it lies on no other component. The union of the remaining components is closed in both the Zariski and the usual complex topologies, so the point is isolated in $V_n$. Thus to prove both isolation and finiteness it suffices to rule out a positive-dimensional component through any point of $\mathcal S_n$.

On $V_n$ we have $r_{ij}^{-1}=r_{ij}^2(1-\delta_i\delta_j)$, so the potential $\mathcal U=\sum_{i<j}m_i m_j/r_{ij}$ is a polynomial in the coordinates. Multiplying row $i$ by $m_i\delta_i/2$ and summing over $i$ gives
\[
 0=\frac{\mu}{2}\sum_i m_i\delta_i
 =\sum_{i<j}m_i m_j\delta_i\delta_j r_{ij}^2
 =\sum_{i<j}m_i m_jr_{ij}^2-\mathcal U.
\]
Put $W=\sum_{i<j}m_i m_j$. At $Q\in\mathcal S_n$ all distances are positive. Adding twice the potential to the weighted sum of squared distances and subtracting $3W$ gives
\[
 3(\mathcal U(Q)-W)=\sum_{i<j}m_i m_j
 \frac{(r_{ij}(Q)-1)^2(r_{ij}(Q)+2)}{r_{ij}(Q)}\ge0.
\]
Equality would force all $r_{ij}(Q)=1$, so at most one $\delta_i(Q)$ could be nonzero. Mass balance would then give $\delta(Q)=0$, contrary to $Q\in\mathcal S_n$.

\begin{lemma}[The compact curve and the two constant sums]
\label{js:constants}
Suppose that $Q\in\mathcal S_n$ lies on a positive-dimensional irreducible component of $V_n$. Then there is a compact connected Riemann surface $X$ carrying a meromorphic solution $(\delta,r,\mu)$ of \eqref{js:angular} with at least one nonconstant $\delta_i$. On $X$, with $U_0=\mathcal U(Q)$, we have
\begin{equation}\label{js:constant-sums}
 \mathcal U=\sum_{i<j}\frac{m_i m_j}{r_{ij}}
 =\sum_{i<j}m_i m_jr_{ij}^2=U_0>W.
\end{equation}
\end{lemma}
\begin{proof}
Let $Y$ be such a component. If $\dim Y=1$, take $C=Y$. Otherwise some coordinate $y$ is nonconstant on $Y$, since constant coordinates would make $Y$ a point. The ring $A=\mathbb C[Y]$ is a finitely generated $\mathbb C$-algebra and a Noetherian domain. The element $y-y(Q)$ is nonzero and vanishes at $Q$, so it is a nonunit. Each irreducible component of the section $y=y(Q)$ corresponds to a prime $\mathfrak p$ minimal over $(y-y(Q))$. This prime has height one, so $\dim(A/\mathfrak p)=\dim Y-1$ \cite[Chap.~I, \S1, Prop.~1.7, Thms.~1.8A(b), 1.11A and Exercise~1.8]{Har77}. Retain a component through $Q$ and repeat, choosing a nonconstant coordinate at each step. This gives an irreducible affine curve $C$ with $Q\in C\subset V_n$. The construction works even if $Q$ is singular or is the only real point of $C$.

Choose a nonsingular projective curve $X$ with the same function field as $C$ \cite[Chap.~I, \S4, Cor.~4.5 and \S6, Cor.~6.11]{Har77}. Since $X$ is irreducible and projective, its complex points form a compact connected Riemann surface, also denoted by $X$ \cite[Chap.~II, \S4, Thm.~4.9 and App.~B, \S1]{Har77}. Write $\mathcal M(X)$ for the field of meromorphic functions on $X$. Identifying the two function fields over $\mathbb C$ and using the fraction field of the coordinate ring \cite[Chap.~I, \S3, Thm.~3.2(a) and (d)]{Har77}, we obtain
\[
  \mathbb C[C]\hookrightarrow\mathbb C(C)\simeq_{\mathbb C}\mathbb C(X)\hookrightarrow\mathcal M(X).
\]
For the last inclusion, write a rational function on each affine chart as a quotient of polynomial functions, both holomorphic on the chart. The denominator has only finitely many zeros, since its zero set is a proper closed subset of an irreducible algebraic curve and hence has finitely many components, each a point. Its zeros therefore have finite order. The quotients are meromorphic \cite[Chap.~I, \S3, Def.~3.1]{Gri89} and agree on overlaps by cross multiplication. A nonzero rational function is nonzero on a nonempty open set, so the map is injective.

Thus \eqref{js:angular} holds identically on $X$ for the resulting meromorphic functions $\delta_i,r_{ij},\mu$. If all $\delta_i$ were constant, each $r_{ij}^3$ would be a nonzero complex constant. The corresponding cubic splits into linear factors over $\mathbb C$, so one factor must vanish in the field $\mathcal M(X)$. Thus each $r_{ij}$ would be constant, and any row would make $\mu$ constant. By injectivity all coordinates on $C$ would then be constant, contradicting $\dim C=1$.

Taking meromorphic differentials on $X$ \cite[Chap.~I, \S4, Example~3 and Def.~4.3]{Gri89}, we obtain $d(r_{ij}^{-1})=-\tfrac13 r_{ij}^2\,d(\delta_i\delta_j)$ from $r_{ij}^{-3}=1-\delta_i\delta_j$. The row equations and mass balance give
\[
 d\mathcal U=-\frac13\sum_i m_i\,d\delta_i\sum_{j\ne i}m_j\delta_jr_{ij}^2
 =-\frac{\mu}{3}\,d\!\left(\sum_i m_i\delta_i\right)=0.
\]
Only the constant term can remain in any Laurent expansion of $\mathcal U$. Since $X$ is connected, $\mathcal U$ is constant on $X$. The embedding $\mathbb C[C]\hookrightarrow\mathcal M(X)$ fixes $\mathbb C$, so $\mathcal U\in\mathbb C[C]$ must already be constant on $C$. Evaluating at $Q$ identifies this constant with $U_0=\mathcal U(Q)$, even if $Q$ is singular on $C$. The equality of the two sums on $V_n$ and the strict bound at $Q$ now give \eqref{js:constant-sums}.
\end{proof}

\section{Local order analysis}\label{js:local-analysis}

From now on take $n=5$. Fix an arbitrary $Q\in\mathcal S_5$ and suppose, for a contradiction, that a positive-dimensional irreducible component of $V_5$ passes through $Q$. We use the meromorphic solution on $X$ given by Lemma~\ref{js:constants}. The distances on $X$ may be complex, but the common value in \eqref{js:constant-sums} is the real constant $U_0=\mathcal U(Q)>W$.

\subsection{Local orders and expansions}\label{js:local-orders}
At $P\in X$ choose a local holomorphic coordinate $s$ with $s(P)=0$ \cite[Chap.~I, \S2, Def.~2.3]{Gri89}. For a nonzero meromorphic germ $f$, its order $\operatorname{ord}_P(f)$ is the exponent of the first nonzero term in its Laurent expansion \cite[Chap.~I, \S3, Def.~3.4]{Gri89}. Thus $f=s^{\operatorname{ord}_P(f)}h$ with $h$ holomorphic and $h(0)\ne0$. Set $\operatorname{ord}_P(0)=+\infty$. Orders add in products. Factoring the lowest power of $s$ out of a sum gives the minimum of its term orders as a lower bound, attained if the minimum is unique.

Put $\alpha_i=-\operatorname{ord}_P(\delta_i)$. If $\delta_i\equiv0$, then $\alpha_i=-\infty$ and every $r_{ij}^3$ with $j\ne i$ is identically one. For $\delta_i\not\equiv0$ write
\begin{equation}\label{js:gale-expansions}
  \delta_i=d_i s^{-\alpha_i}(1+O(|s|)),\qquad
  d_i\in\mathbb C\setminus\{0\}.
\end{equation}
For $i<j$, write $r_{ij}=h_{ij}s^{\zeta_{ij}}(1+O(|s|))$ with $h_{ij}=h_{ji}\ne0$. By \eqref{js:angular}, the order of $r_{ij}$ and the leading coefficient $u_{ij}$ of $m_i m_j/r_{ij}$ are
\begin{equation}\label{js:distance-order}
  \zeta_{ij}=\zeta_{ji}=\operatorname{ord}_P(r_{ij})
    =-\tfrac13\operatorname{ord}_P(1-\delta_i\delta_j),\qquad
  u_{ij}=u_{ji}=\frac{m_i m_j}{h_{ij}} .
\end{equation}
Thus $r_{ij}$ vanishes if $\delta_i\delta_j$ has a pole and has a pole if $(\delta_i\delta_j)(P)=1$. If the product vanishes, $r_{ij}(P)^3=1$. At a \emph{Gale pole}, where $\alpha=\max_i\alpha_i>0$, call $I=\{i:\alpha_i=\alpha\}$ the \emph{dominant} set. Comparing first coefficients in \eqref{js:angular} for distinct $i,j\in I$ gives
\begin{equation}\label{js:dominant-expansions}
  \zeta_{ij}=2\alpha/3,\qquad
  r_{ij}=h_{ij}s^{2\alpha/3}(1+O(|s|)),\qquad
  h_{ij}^3=-\frac1{d_i d_j}.
\end{equation}
Thus $3\mid\alpha$ if $|I|\ge2$. For $f$ holomorphic with $f(P)\ne0$,
\begin{equation}\label{js:local-cube-difference}
  f-f(P)=\frac{f^3-f(P)^3}{f^2+f f(P)+f(P)^2},
\end{equation}
so the two differences have the same order, since the denominator is $3f(P)^2\ne0$ at $P$.

\subsection{The multiplier at finite Gale points}\label{js:finite-points}
Suppose all $a_i=\delta_i(P)$ are finite. Join $i,j$ in $G_P$ when $a_i a_j=1$, precisely when $r_{ij}$ has a pole. A vertex with no edge is isolated. In the figures $H_n$ joins all pairs of $n$ vertices and $H_{p,q}$ joins all pairs across two parts of sizes $p,q$.

\begin{lemma}\label{js:isolated-vertex}
At every finite Gale point $P$, the graph $G_P$ has an isolated vertex and $\mu$ is holomorphic at $P$.
\end{lemma}
\begin{proof}
Put
\[
\begin{gathered}
 b_i=m_i a_i \quad(1\le i\le5),\\
 B=\sum_{i=1}^{5}|b_i|,\qquad
 E_b=\sum_{\substack{1\le i<j\le5\\ij\in E(G_P)}}|b_i b_j|.
\end{gathered}
\]
The sum defining $E_b$ counts each edge once. Since all $\delta_i$ are finite at $P$, \eqref{js:angular} makes every $r_{ij}^{-1}$ holomorphic there. We can therefore evaluate the potential term by term. On an edge, $r_{ij}^{-1}(P)=0$ and $|b_i b_j|=m_i m_j$. On a nonedge, $|r_{ij}^{-1}(P)|=|1-a_i a_j|^{1/3}\le 1+|a_i a_j|/3$, since $(1+t/3)^3\ge1+t$ for $t\ge0$. In bounding $3U_0$, each edge thus removes $3m_i m_j+|b_i b_j|=4|b_i b_j|$ from the sum of the bounds for all pairs. The triangle inequality in \eqref{js:constant-sums} gives
\[
  0<3(U_0-W)\le\sum_{i<j}|b_i b_j|-4E_b
       =\frac{B^2-\sum_i|b_i|^2}{2}-4E_b .
\]
Consequently,
\begin{equation}\label{js:cube-root-bound}
  8E_b<B^2 .
\end{equation}
If $G_P$ is connected, the vertex values alternate between $a$ and $a^{-1}$ along every path (Figure~\ref{js:fig-connected}). For $a^2=1$, mass balance $\sum_i b_i=0$ is impossible. Otherwise the two value classes form a complete bipartite graph. Within either class the $b_i$ have the same argument, so the sum of their moduli equals the modulus of their sum. The two class sums are opposites by mass balance. Thus each class contributes $B/2$ to $B$, and summing over all cross pairs gives $E_b=(B/2)^2$, contrary to \eqref{js:cube-root-bound}.

\begin{figure}[htbp]
\centering
\begin{minipage}[b]{0.31\textwidth}
\centering
\begin{tikzpicture}[finite graph]
 \path[use as bounding box] (-1.6,-1.8) rectangle (1.6,1.8);
 \foreach \i in {1,...,5}
  \coordinate (v\i) at ({90-72*(\i-1)}:1.25);
 \foreach \i/\j in {1/2,1/3,1/4,1/5,2/3,2/4,2/5,3/4,3/5,4/5}
  \draw (v\i)--(v\j);
 \foreach \i in {1,...,5} \node at (v\i) {$\i$};
\end{tikzpicture}
\par\small (a) $H_5$
\end{minipage}\hfill
\begin{minipage}[b]{0.31\textwidth}
\centering
\begin{tikzpicture}[finite graph]
 \path[use as bounding box] (-0.4,-1.8) rectangle (2.4,1.8);
 \coordinate (v1) at (0,0);
 \foreach \i/\y in {2/1.5,3/0.5,4/-0.5,5/-1.5}
  \coordinate (v\i) at (2,\y);
 \foreach \j in {2,...,5} \draw (v1)--(v\j);
 \foreach \i in {1,...,5} \node at (v\i) {$\i$};
\end{tikzpicture}
\par\small (b) $H_{1,4}$
\end{minipage}\hfill
\begin{minipage}[b]{0.31\textwidth}
\centering
\begin{tikzpicture}[finite graph]
 \path[use as bounding box] (-0.4,-1.8) rectangle (2.4,1.8);
 \coordinate (v1) at (0,1);
 \coordinate (v2) at (0,-1);
 \foreach \i/\y in {3/1.5,4/0,5/-1.5}
  \coordinate (v\i) at (2,\y);
 \foreach \i in {1,2} \foreach \j in {3,4,5}
  \draw (v\i)--(v\j);
 \foreach \i in {1,...,5} \node at (v\i) {$\i$};
\end{tikzpicture}
\par\small (c) $H_{2,3}$
\end{minipage}
\caption{Connected candidates for $G_P$, up to relabeling.}
\label{js:fig-connected}
\end{figure}

It remains to consider disconnected graphs with no isolated vertices. Each component has at least two vertices, so the only split is $3+2$. After relabeling, the components are an edge $45$ and a path or triangle on $I_p=\{1,2,3\}$ (Figure~\ref{js:fig-disconnected}).

Let $\zeta=-\min_{1\le i<j\le5}\zeta_{ij}>0$ be the largest pole order among the distances. Every edge satisfies $\zeta_{ij}<0$, but only edges with $\zeta_{ij}=-\zeta$ contribute to the coefficient of $s^{-2\zeta}$ in the rows. Set $\beta_{ij}=m_i m_j h_{ij}^2$ for these edges and $\beta_{ij}=0$ for all other pairs, including edges of smaller pole order. Denote the coefficient of $s^{-2\zeta}$ in $\mu$ by $\mu_0$. Multiplying row $i$ of \eqref{js:angular} by $b_i$ and using $a_i a_j=1$ on every contributing edge gives
\begin{equation}\label{js:maximal-row-sum}
  \sum_{j\ne i}\beta_{ij}=\mu_0 b_i .
\end{equation}
Thus $\beta_{45}=\mu_0 b_4=\mu_0 b_5$ and $2\beta_{ij}=\mu_0(b_i+b_j-b_k)$ for $\{i,j,k\}=I_p$. At least one distance attains the maximal pole order $\zeta$, so its $\beta_{ij}$ is nonzero. If $\mu_0=0$, these formulas would force every $\beta_{ij}$ to vanish. Hence $\mu_0\ne0$. Since $b_4b_5=m_4m_5\ne0$, we get $b_4=b_5$ and $\beta_{45}\ne0$, so $\zeta_{45}=-\zeta$.

\begin{figure}[htbp]
\centering
\begin{minipage}[b]{0.47\textwidth}
\centering
\begin{tikzpicture}[finite graph]
 \path[use as bounding box] (-0.4,-1.4) rectangle (5.4,1.4);
 \foreach \i/\x/\y in {1/1/1,2/0/-1,3/2/-1,4/3.5/0,5/5/0}
  \coordinate (v\i) at (\x,\y);
 \foreach \i/\j in {1/2,1/3,2/3,4/5} \draw (v\i)--(v\j);
 \foreach \i in {1,...,5} \node at (v\i) {$\i$};
\end{tikzpicture}
\par\small (a) Triangle and edge
\end{minipage}\hfill
\begin{minipage}[b]{0.47\textwidth}
\centering
\begin{tikzpicture}[finite graph]
 \path[use as bounding box] (-0.4,-1.4) rectangle (5.4,1.4);
 \foreach \i/\x/\y in {1/1/0,2/0/1,3/0/-1,4/3.5/0,5/5/0}
  \coordinate (v\i) at (\x,\y);
 \foreach \i/\j in {1/2,1/3,4/5} \draw (v\i)--(v\j);
 \foreach \i in {1,...,5} \node at (v\i) {$\i$};
\end{tikzpicture}
\par\small (b) Path on three vertices and edge
\end{minipage}
\caption{Disconnected candidates for $G_P$ without isolated vertices.}
\label{js:fig-disconnected}
\end{figure}

\smallskip\noindent\emph{Path.} Label the path $2$--$1$--$3$. Then $\beta_{23}=0$ gives $b_1=b_2+b_3=-b_4=-b_5$ by mass balance. In particular, $m_4m_5=b_4b_5=b_1(b_2+b_3)=m_1(m_2+m_3)$. Since $a_2=a_3$, we have $|b_2|+|b_3|=|b_1|$ and hence $B=4|b_1|$. The path contributes $|b_1|(|b_2|+|b_3|)=|b_1|^2$ and the edge $45$ contributes $|b_4b_5|=|b_1|^2$. Thus $E_b=2|b_1|^2=B^2/8$, contrary to \eqref{js:cube-root-bound}.

\smallskip\noindent\emph{Triangle.} The triangle values are all $1$ after a simultaneous sign change of $(\delta,\mu)$ if necessary. Write $M_p=m_1+m_2+m_3$ and $W_p=m_1m_2+m_1m_3+m_2m_3$. Then $b_4=b_5=-M_p/2$, $m_4m_5=M_p^2/4$ and $h_{45}^2=-2\mu_0/M_p$. Since $B=2M_p$ and $E_b=W_p+M_p^2/4$, it suffices to show
\begin{equation}\label{js:triangle-weight-bound}
  W_p\ge M_p^2/4 .
\end{equation}
For $\{i,j,k\}=I_p$, \eqref{js:maximal-row-sum} gives
\begin{equation}\label{js:triangle-edge-squares}
  2\beta_{ij}=\mu_0(M_p-2m_k),\qquad
  h_{ij}^2=\frac{\mu_0(M_p-2m_k)}{2m_i m_j}\quad(\beta_{ij}\ne0).
\end{equation}
If each $m_i\le M_p/2$ on $I_p$, then $\sum_{i\in I_p}m_i^2\le M_p^2/2$ and $2W_p=M_p^2-\sum_{i\in I_p}m_i^2$ gives \eqref{js:triangle-weight-bound}. By \eqref{js:triangle-edge-squares}, if an edge $ij$ of the triangle has smaller pole order, then $\beta_{ij}=0$ and the opposite mass $m_k$ equals $M_p/2$.

Now suppose one mass in the triangle exceeds $M_p/2$. No mass in the triangle equals $M_p/2$. By \eqref{js:triangle-edge-squares} all three triangle edges, as well as $45$, have order $-\zeta$. On each of these edges $\delta_i\delta_j=1+O(|s|^{3\zeta})$. For each vertex $i$ of the triangle, the quotient $(\delta_i\delta_j)(\delta_i\delta_k)/(\delta_j\delta_k)$ gives $\delta_i^2=1+O(|s|^{3\zeta})$, where $j,k$ are the other two vertices. Since $\delta_i(P)=1$, we get $\delta_i=1+O(|s|^{3\zeta})$.

Subtracting rows 4 and 5 gives $(m_4\delta_4-m_5\delta_5)r_{45}^2=O(1)$, since the cross distances are holomorphic. Dividing by $r_{45}^2$ gives $m_4\delta_4-m_5\delta_5=O(|s|^{2\zeta})$. Mass balance gives $m_4\delta_4+m_5\delta_5=-M_p+O(|s|^{3\zeta})$. Together these estimates yield $\delta_q=a_q+O(|s|^{2\zeta})$ for $q\in\{4,5\}$.

For $i\in I_p$ and $q\in\{4,5\}$, we now have $\delta_i\delta_q=a_i a_q+O(|s|^{2\zeta})$. Since $r_{iq}^{-1}(P)\ne0$, \eqref{js:local-cube-difference} gives $r_{iq}^{-1}=r_{iq}^{-1}(P)+O(|s|^{2\zeta})$. As $2\zeta>\zeta$, none of these six terms contributes to the coefficient of $s^\zeta$ in the constant potential. The four remaining terms therefore satisfy
\begin{equation}\label{js:finite-clique-potential}
  u_{12}+u_{13}+u_{23}+u_{45}=0,\qquad u_{45}=\frac{M_p^2}{4h_{45}} .
\end{equation}
Let $k$ be the index with $m_k>M_p/2$ and let $\{i,j\}=I_p\setminus\{k\}$. In \eqref{js:triangle-edge-squares}, $M_p-2m_k<0$ while $M_p-2m_i$ and $M_p-2m_j$ are positive. Using also $h_{45}^2=-2\mu_0/M_p$ and cancelling the common factor $\mu_0$ in each ratio gives
\[
 \left(\frac{h_{ik}}{h_{jk}}\right)^2>0,\qquad \left(\frac{h_{ik}}{h_{ij}}\right)^2<0,\qquad \left(\frac{h_{ik}}{h_{45}}\right)^2<0.
\]
Multiply \eqref{js:finite-clique-potential} by $h_{ik}$. The $ik$ and $jk$ terms are real, and the $ij$ and $45$ terms are purely imaginary. Taking imaginary parts gives $h_{ik}(u_{ij}+u_{45})=0$, so $u_{ij}=-u_{45}$. Squaring gives
\[
 \frac{2(m_i m_j)^3}{\mu_0(M_p-2m_k)}=u_{ij}^2=u_{45}^2=-\frac{M_p^5}{32\mu_0},
\]
and hence
\[
  \frac{2m_k}{M_p}-1
  =\left(\frac{4m_i m_j}{M_p^2}\right)^3.
\]
Therefore
\[
  \frac{4W_p}{M_p^2}-1
  =\frac{4m_i m_j}{M_p^2}
   -\left(\frac{2m_k}{M_p}-1\right)^2
  =\frac{4m_i m_j}{M_p^2}
   -\left(\frac{4m_i m_j}{M_p^2}\right)^6>0,
\]
since $0<4m_i m_j/M_p^2<1$. This proves \eqref{js:triangle-weight-bound} and excludes the triangle. Thus some vertex is isolated, and its row makes $\mu$ holomorphic.
\end{proof}

\subsection{The multiplier at Gale poles}\label{js:poles}
For $i\in I$ put $g_i=m_i^3d_i$ and define
\begin{equation}\label{js:four-row-coefficients}
  \gamma_i=\sum_{j\in I\setminus\{i\}}u_{ij},\qquad
  \eta=\sum_{\substack{i<j\\i,j\in I}}u_{ij}
      =\tfrac12\sum_{i\in I}\gamma_i .
\end{equation}
After relabeling, take $I=\{1,\ldots,|I|\}$. Let $J_P$ consist of the $i\in I$ for which every $r_{ij}$ with $j\notin I$ is holomorphic at $P$.

\begin{lemma}\label{js:pole-count}
At every Gale pole $P$, we have $0<\operatorname{ord}_P(\mu)=\alpha/3<\infty$.
\end{lemma}
\begin{proof}
We first show that at every $P\in X$ there is a pair $i<j$ with $\operatorname{ord}_P(\delta_i\delta_j)=0$. If no product $\delta_i\delta_j$ with $i<j$ had order zero at $P$, each such product would either vanish or have a pole there. By \eqref{js:angular}, this would give $r_{ij}(P)^3\in\{0,1\}$ for every pair. Hence $|r_{ij}(P)|\le1$, and \eqref{js:constant-sums} would imply
\[
  U_0=\left|\sum_{i<j}m_i m_j r_{ij}(P)^2\right|
  \le\sum_{i<j}m_i m_j|r_{ij}(P)|^2\le W,
\]
contrary to $U_0>W$.

\smallskip\noindent\emph{Dominant terms.} Now suppose that $P$ is a Gale pole. Mass balance gives $\sum_{i\in I}m_i d_i=\sum_{i\in I}g_i/m_i^2=0$, so $|I|\ge2$. Each pair $i<j$ with at least one index outside $I$ satisfies $\operatorname{ord}_P(\delta_i\delta_j)>-2\alpha$, so its distance has order $\zeta_{ij}<2\alpha/3$ by \eqref{js:distance-order}. Hence the $s^{-2\alpha/3}$ coefficient of the constant potential is $\eta=0$. A single internal edge has $u_{ij}\ne0$, excluding $|I|=2$. Since $\operatorname{ord}_P(\delta_i\delta_j)=-2\alpha$ for distinct $i,j\in I$, any pair whose product has order zero must contain an index outside $I$. Thus $|I|\in\{3,4\}$.

If $|I|=4$, such a pair consists of the unique index $j\notin I$ and some $i\in I$. It follows that
\[
  0=\operatorname{ord}_P(\delta_i\delta_j)
   =-\alpha+\operatorname{ord}_P(\delta_j),
\]
so $\operatorname{ord}_P(\delta_j)=\alpha$. When $|I|=3$, a product of order zero could involve the two outside indices.

\smallskip\noindent\emph{Choosing a row.} In row $i\in I$ each internal term has order $\alpha/3$ and coefficient $m_jd_jh_{ij}^2=-u_{ij}/(m_i d_i)$ by \eqref{js:dominant-expansions}.

For $i\in I$ and $j\notin I$, use $\delta_i\delta_j r_{ij}^2=r_{ij}^2-r_{ij}^{-1}$. If $\zeta_{ij}\ge0$, then $\operatorname{ord}_P(\delta_j r_{ij}^2)\ge\alpha-\zeta_{ij}>\alpha/3$. If $\zeta_{ij}<0$, then $1-\delta_i\delta_j=r_{ij}^{-3}$ vanishes at $P$. Thus $\operatorname{ord}_P(\delta_j)=\alpha$ and $d_i d_j=(\delta_i\delta_j)(P)=1$ by \eqref{js:gale-expansions}. In this case $\delta_j r_{ij}^2$ has order $\alpha+2\zeta_{ij}$.

For $i\in J_P$ all cross distances $r_{ij}$ with $j\notin I$ are holomorphic at $P$, so
\begin{equation}\label{js:four-row-expansion}
  \mu(s)=s^{\alpha/3}\left(-\frac{\gamma_i}{m_i d_i}+o(1)\right)
       \qquad(i\in J_P).
\end{equation}
This expansion still allows the displayed coefficient to vanish. It suffices to find one $i\in J_P$ with $\gamma_i\ne0$.

Fix $i\in I$. We claim that $i\in J_P$ whenever $d_i\ne d_k$ for all $k\in I\setminus\{i\}$. Suppose otherwise and choose a cross distance $r_{ij}$ of largest pole order in row $i$. Then $\zeta=-\zeta_{ij}=-\min_{k\notin I}\zeta_{ik}>0$, $\operatorname{ord}_P(\delta_j)=\alpha$ and $d_j=1/d_i$.

In row $j$, the term $m_i\delta_i r_{ij}^2$ has order $-\alpha-2\zeta$. For $k\in I\setminus\{i\}$, we have $(\delta_k\delta_j)(P)=d_k/d_i\ne1$, so $\zeta_{kj}=0$ and the corresponding term has order $-\alpha$. For $k\notin I\cup\{j\}$, $\operatorname{ord}_P(\delta_k\delta_j)=\alpha-\alpha_k>0$. Hence $r_{kj}(P)^3=1$ and $\operatorname{ord}_P(m_k\delta_k r_{kj}^2)=-\alpha_k>-\alpha$.

Thus row $j$ has a unique term of lowest order. In row $i$ every cross term has order at least $\min\{\alpha/3,\alpha-2\zeta\}$ by our choice of $j$. The two rows therefore require
\[
  \begin{aligned}
    \text{row }j\quad &\operatorname{ord}_P(\mu)=-\alpha-2\zeta,\\
    \text{row }i\quad &\operatorname{ord}_P(\mu)\ge\min\{\alpha/3,\alpha-2\zeta\}>-\alpha-2\zeta.
  \end{aligned}
\]
This contradiction proves $i\in J_P$.

When $|I|=3$, mass balance rules out $d_1=d_2=d_3$. Hence at least one of these three coefficients differs from both of the others. The corresponding index $i$ therefore belongs to $J_P$, and for $\{j,k\}=I\setminus\{i\}$ we have $\gamma_i=\eta-u_{jk}=-u_{jk}\ne0$.

\smallskip\noindent\emph{Cross distances for four dominant indices.} Take $I=\{1,2,3,4\}$, so $\operatorname{ord}_P(\delta_5)=\alpha$. Put $M_I=\sum_{i\in I}m_i$. Set
\[
  N_P:=\#\{i\in I\mid \zeta_{i5}<0\}=4-|J_P|.
\]
Since $(\delta_i\delta_5)(P)=d_i d_5$, we have $\zeta_{i5}<0$ exactly when $d_i=1/d_5$. If $N_P=1$, the corresponding $d_i$ would differ from all other dominant coefficients. The row comparison would then give $i\in J_P$, a contradiction. If $N_P=4$, all four $d_i$ would equal $1/d_5$, contrary to mass balance. Thus $J_P\ne\varnothing$, and \eqref{js:four-row-expansion} gives $\mu=O(|s|^{\alpha/3})$. This bound still allows $\mu\equiv0$.

To estimate the contribution to $\mathcal U$ from pairs in $I$, first use \eqref{js:angular} and row 5 to obtain
\[
  m_5\sum_{i\in I}m_i(r_{i5}^2-r_{i5}^{-1})
  =m_5\delta_5\sum_{i\in I}m_i\delta_i r_{i5}^2=m_5\delta_5\mu.
\]
Each internal squared distance has order $4\alpha/3$ by \eqref{js:dominant-expansions}, and $\delta_5$ has order $\alpha$. Subtracting the two sums in \eqref{js:constant-sums}, moving the cross terms to the right and using the bound on $\mu$ gives
\begin{equation}\label{js:four-potential-coefficient}
  \mathcal U_I:=\sum_{\substack{i<j\\i,j\in I}}\frac{m_i m_j}{r_{ij}}
  =\sum_{\substack{i<j\\i,j\in I}}m_i m_jr_{ij}^2+m_5\delta_5\mu
  =O(|s|^{4\alpha/3}).
\end{equation}
If $N_P=3$, label the sole holomorphic cross distance $r_{45}$. Since $d_1=d_2=d_3=1/d_5$, mass balance gives $r_{45}(P)^{-3}=1-d_4d_5=M_I/m_4$. By \eqref{js:four-potential-coefficient}, $\mathcal U_I$ tends to zero, as do $r_{15}^{-1},r_{25}^{-1},r_{35}^{-1}$. The potential identity gives $U_0=m_4m_5/r_{45}(P)$. Taking absolute values, we find
\[
  U_0=\frac{m_4m_5}{|r_{45}(P)|}=m_5m_4^{2/3}M_I^{1/3}<m_5M_I<W,
\]
contrary to \eqref{js:constant-sums}. Hence $N_P\in\{0,2\}$.

\smallskip\noindent\emph{Why the leading term cannot cancel.} By \eqref{js:distance-order} and \eqref{js:dominant-expansions}, $u_{ij}^3=-m_i^3m_j^3d_i d_j=-g_i g_j$ for distinct $i,j\in I$. For opposite edges $ij$ and $kl$ with $\{i,j,k,l\}=I$, the sum $\gamma_i+\gamma_j$ counts $u_{ij}$ twice, omits $u_{kl}$, and counts each of the other four terms in $\eta$ once. Thus
\begin{equation}\label{js:four-phase-rows}
  u_{ij}-u_{kl}=\gamma_i+\gamma_j-\eta,\qquad
  (u_{ij}/u_{kl})^3=g_i g_j/(g_k g_l).
\end{equation}

Suppose, for a contradiction, that $\gamma_i=0$ for every $i\in J_P$. We first show that we can label the four dominant indices so that $g_1/g_2>0$ and $\gamma_3=\gamma_4=0$.

If $N_P=2$, relabel the indices so that $r_{15}$ and $r_{25}$ have poles at $P$. Then $J_P=\{3,4\}$, so $\gamma_3=\gamma_4=0$. Since $d_1d_5=d_2d_5=1$, we have $d_1=d_2$ and hence $g_1/g_2=(m_1/m_2)^3>0$.

If $N_P=0$, then $J_P=I$, so all four $\gamma_i$ vanish. Since $\eta=0$, the first identity in \eqref{js:four-phase-rows} gives $u_{ij}=u_{kl}$ for every pair of opposite edges. The second identity then gives $g_i g_j=g_k g_l$. Fix distinct $i,j\in I$ and let $\{k,l\}=I\setminus\{i,j\}$. Pairing $ik$ with $jl$ and $jk$ with $il$ gives
\[
  g_i g_k=g_j g_l,\qquad g_j g_k=g_i g_l.
\]
Since the $g_i$ are nonzero, division gives $g_i/g_j=g_j/g_i$, hence $g_i^2=g_j^2$. Each of the four coefficients therefore belongs to $\{g_1,-g_1\}$, so at least two are equal. Label two equal coefficients $g_1$ and $g_2$. Then $g_1/g_2=1$, and the remaining indices still satisfy $\gamma_3=\gamma_4=0$.

In both cases, $\gamma_3=\gamma_4=\eta=0$. Applying \eqref{js:four-phase-rows} to the opposite edges $34$ and $12$ gives
\[
  u_{34}-u_{12}=\gamma_3+\gamma_4-\eta=0,\qquad
  g_3g_4=\left(\frac{u_{34}}{u_{12}}\right)^3 g_1g_2=g_1g_2.
\]

Set $\tau=(g_1/g_2)^{1/3}>0$. For each $(k,l)\in\{(3,4),(4,3)\}$, the identity $\gamma_k=0$ gives $u_{1k}+u_{2k}=-u_{34}$. Since $u_{ij}^3=-g_i g_j$ for distinct $i,j\in I$, we have
\[
  \left(\frac{u_{1k}}{u_{2k}}\right)^3
  =\frac{-g_1g_k}{-g_2g_k}
  =\frac{g_1}{g_2}=\tau^3.
\]
Thus $\omega_k:=u_{1k}/(\tau u_{2k})$ satisfies $\omega_k^3=1$. Using $g_1g_2=g_3g_4$ and the cubes of the $u_{ij}$, we obtain
\[
  \left(\frac{|u_{34}|^2}{|u_{1k}u_{2k}|}\right)^3
  =\frac{|g_3g_4|^2}{|g_1g_2|\,|g_k|^2}
  =\left|\frac{g_l}{g_k}\right|.
\]
Since $u_{1k}/u_{2k}=\tau\omega_k$ and $\operatorname{Re}\omega_k\ge-1/2$, it follows that
\[
 \begin{aligned}
  |g_l/g_k|^{1/3}
    &=\frac{|u_{34}|^2}{|u_{1k}u_{2k}|}
     =\frac{|u_{1k}+u_{2k}|^2}{|u_{1k}u_{2k}|}\\
    &=\tau+\tau^{-1}+2\operatorname{Re}\omega_k
    \ge\tau+\tau^{-1}-1\ge1 .
 \end{aligned}
\]
For $k=3$ and $k=4$ the left-hand sides are reciprocals. Since each is at least one, both equal one and equality holds throughout. Thus $\tau=1$ and $\operatorname{Re}\omega_3=\operatorname{Re}\omega_4=-1/2$.

Since $g_1/g_2=\tau^3=1$, we have $g_1=g_2$. For $k=3,4$, we have $\omega_k^3=1$ and $\omega_k\ne1$, so $1+\omega_k+\omega_k^2=0$. Hence $u_{34}=-(1+\omega_k)u_{2k}=\omega_k^2u_{2k}$. Cubing and using $\omega_k^6=1$ and $u_{ij}^3=-g_i g_j$, we obtain
\[
  \begin{aligned}
    -g_3g_4 &= u_{34}^3=u_{23}^3=-g_2g_3 \qquad &(k=3),\\
    -g_3g_4 &= u_{34}^3=u_{24}^3=-g_2g_4 \qquad &(k=4).
  \end{aligned}
\]
Since each $g_i=m_i^3d_i$ is nonzero, cancelling $g_3$ in the first row and $g_4$ in the second gives $g_4=g_2$ and $g_3=g_2$, respectively. Thus $g_1=g_2=g_3=g_4=g\ne0$. Mass balance now gives
\[
  0=\sum_{i\in I}m_i d_i
   =\sum_{i\in I}\frac{g_i}{m_i^2}
   =g\sum_{i\in I}\frac{1}{m_i^2}.
\]
Since all masses are positive, the last sum is strictly positive. This forces $g=0$, a contradiction. Thus some $i\in J_P$ has $\gamma_i\ne0$.

In both the three- and four-index cases, all rows in \eqref{js:four-row-expansion} represent the same $\mu$. Their coefficients $-\gamma_i/(m_i d_i)$ therefore agree and are nonzero, proving $0<\operatorname{ord}_P(\mu)=\alpha/3<\infty$.
\end{proof}

\subsection{Completion of the proof}\label{js:compact-contradiction}
\begin{proof}[Proof of Proposition~\ref{js:reduced-finiteness} and Theorem~\ref{js:theorem}]
Every holomorphic function on the compact connected $X$ is constant \cite[Chap.~I, \S3, Thm.~3.3]{Gri89}, so a nonconstant Gale coordinate has a pole. By Lemmas~\ref{js:isolated-vertex} and~\ref{js:pole-count}, $\mu$ is holomorphic on $X$, hence constant. Yet at any Gale pole $P$, Lemma~\ref{js:pole-count} gives $0<\operatorname{ord}_P(\mu)=\alpha/3<\infty$. A nonzero constant has order zero, and the zero function has order $+\infty$. Both possibilities are excluded. Since $Q\in\mathcal S_5$ was arbitrary, no positive-dimensional component of $V_5$ meets $\mathcal S_5$. By Section~\ref{js:section}, each point of $\mathcal S_5$ is an isolated point of $V_5$ and there are only finitely many such points. The Gale reduction in Subsection~\ref{js:setup} gives finiteness up to similarity in exact affine dimension three.
\end{proof}

\begin{remark}[The planar four-body case]\label{js:four-body}
If a positive-dimensional component of $V_4$ met $\mathcal S_4$, Lemma~\ref{js:constants} would again give a compact connected Riemann surface $X$ with a nonconstant Gale coordinate and $U_0>W$.

At a finite Gale point $P$, the proof of Lemma~\ref{js:isolated-vertex} with four indices gives \eqref{js:cube-root-bound} and excludes connected graphs. Without an isolated vertex, $G_P$ would then consist of two disjoint edges, say $12$ and $34$. Subtracting the rows at the ends of each edge and comparing the pole terms gives $b_1=b_2$ and $b_3=b_4$. The comparison on each edge is independent of the pole order on the other edge. Mass balance gives $b_1=-b_3$, so $B=4|b_1|$ and $E_b=2|b_1|^2=B^2/8$, contradicting \eqref{js:cube-root-bound}. Thus the row of an isolated vertex makes $\mu$ holomorphic at $P$.

At a Gale pole, mass balance and $\eta=0$ give $|I|\ge3$ as in the proof of Lemma~\ref{js:pole-count}. If $|I|=4$, all six distances vanish by \eqref{js:dominant-expansions}, contradicting \eqref{js:constant-sums}. Thus $|I|=3$, and the three-index argument in the proof of Lemma~\ref{js:pole-count} gives $\operatorname{ord}_P(\mu)=\alpha/3>0$. As in Subsection~\ref{js:compact-contradiction}, this is impossible. Hence every point of $\mathcal S_4$ is isolated in $V_4$, and $\mathcal S_4$ is finite. With $x_4$ as the reference point, the Gram matrix argument of Subsection~\ref{js:setup} gives finiteness up to similarity for noncollinear planar four-body central configurations. With labels fixed, each class allowing reflections splits into at most two classes under orientation-preserving similarities. This recovers the noncollinear case of \cite[Thm.~1]{HM06}.
\end{remark}

\appendix
\section{An exceptional mass relation of Hampton and Jensen}\label{js:hj-comparison}

For a vector $w=(w_{ij})_{i<j}$, the weight of $r^v=\prod_{i<j}r_{ij}^{v_{ij}}$ is $\langle w,v\rangle=\sum_{i<j}w_{ij}v_{ij}$. Hampton and Jensen define the initial form of a polynomial as the sum of its terms of maximal weight \cite[Def.~1]{HJ11}. At a point $P$ of the hypothetical curve $X$, we use the orders in \eqref{js:distance-order} to set $w_{ij}(P)=-\zeta_{ij}$. Then
\[
  \operatorname{ord}_P(r^v)=\sum_{i<j}v_{ij}\zeta_{ij}=-\langle w(P),v\rangle.
\]
Thus maximal weight corresponds to lowest Laurent order. A positive, negative or zero component $w_{ij}(P)$ means that $r_{ij}$ has a pole, a zero or a finite nonzero value at $P$, respectively.

In the coordinate order $(12,13,14,15,23,24,25,34,35,45)$, the representative of ray~$[59]$ in \cite[Table~1]{HJ11} is $w=(1,0,0,0,0,0,0,1,1,0)$. Suppose $P$ realizes this ray, so $w(P)$ is a positive multiple of $w$. Since the largest entry of $w$ is $1$, we have
\[
  w(P)=(-\zeta_{ij})_{i<j}=\zeta w,\qquad \zeta=-\min_{i<j}\zeta_{ij}>0.
\]
Thus $r_{12},r_{34},r_{35}$ have the same pole order $\zeta$ and the other seven distances are finite and nonzero. At a Gale pole, mass balance forces at least two dominant indices, so the distance between them vanishes by \eqref{js:dominant-expansions}. Hence all Gale coordinates are finite at $P$.

The pole graph $G_P$ consists of the edge $12$ and the path $4$--$3$--$5$. Keeping the labels of \cite{HJ11} in the path case of Lemma~\ref{js:isolated-vertex}, we obtain from \eqref{js:maximal-row-sum}
\[
  \mu_0 b_1=\beta_{12}=\mu_0 b_2\ne0,\qquad
  \mu_0 b_3=\beta_{34}+\beta_{35}=\mu_0(b_4+b_5).
\]
Thus $b_1=b_2$ and $b_3=b_4+b_5$, so mass balance gives $b_1=-b_3$. Since $a_i a_j=1$ on each edge, we recover the exceptional mass relation
\[
  m_1m_2=b_1b_2=b_3^2=b_3(b_4+b_5)=m_3(m_4+m_5).
\]
For example, $(m_1,\ldots,m_5)=(3,4,2,1,5)$ satisfies this relation.

Since $a_4=a_5=1/a_3$, we have $|b_4|+|b_5|=|b_3|$. Consequently,
\[
  B=4|b_3|,\qquad E_b=|b_1b_2|+|b_3|(|b_4|+|b_5|)=2|b_3|^2=B^2/8.
\]
This contradicts the strict inequality $8E_b<B^2$ in \eqref{js:cube-root-bound}. Hence no point of $X$ can realize ray~$[59]$ even when the masses satisfy the exceptional relation.

More generally, no nonnegative weight vector whose positive edges meet all five vertices can occur as $w(P)$. Nonnegativity precludes a vanishing distance, hence a Gale pole, while the positive edges would leave $G_P$ without an isolated vertex, contrary to Lemma~\ref{js:isolated-vertex}. The exclusion concerns orders on this curve. It does not assert that the corresponding complex initial equations have no solutions.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\urlstyle{same}

\end{document}